\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Two trace obstructions for quantum immanants},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Imm}{\operatorname{Imm}}

\newcommand{\Span}{\mathcal S}
\newcommand{\bb}{\mathbf b}
\newcommand{\dd}{\delta}
\title{Two trace obstructions for quantum immanants}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 13, 2026}
\keywords{Hecke algebra, quantum immanant, Jacobi--Trudi determinant, quantum matrix}
\begin{document}
\begin{abstract}
We give two counterexamples to scalar trace expansions suggested by
Problem~5.8 of Konvalinka and Skandera. We evaluate their immanant
formula on generalized submatrices by repeating indices in order.
For submatrices of the Jacobi--Trudi matrix itself, a diagonal
specialization reduces the obstruction to a trace identity in degree
three. For submatrices of the original quantum matrix, four
coefficients in degree five separate the determinant from the span of
all Hecke trace immanants. This obstruction holds for both principal
minor sums and direct substitution in the quantum determinant.
The positive quantum Goulden--Jackson identity of Jing, Liu and Zhang
uses a different definition on repeated indices.
\end{abstract}
\maketitle

\section{The two questions}

Konvalinka and Skandera \cite[pp.~431--432]{KS} show that a proposed
quantum analogue of the Goulden--Jackson identity, their (5.10),
fails. Their Problem~5.8 asks for a linear combination of character
immanants giving the determinant of a matrix $A$ of Jacobi--Trudi
type. The problem names generalized submatrices of $A$.
The preceding formula and example instead take generalized
submatrices of the original quantum matrix $x$.
We consider both choices, allowing arbitrary scalar coefficients
and all Hecke traces. For each choice an explicit partition rules out
every such expansion.

Throughout, $K$ is a field, $v\in K^\times$, and $\dd=v-v^{-1}$.
The generic case is $K=\mathbb C(v)$ with $v=q^{1/2}$ in \cite{KS}.
Let $x$ be an $n\times n$ matrix of generators of the quantum
polynomial algebra. For every two increasing rows and two increasing
columns the corresponding block $\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
satisfies \cite[(4.3)]{KS}
\[
 ba=vab,\quad ca=vac,\quad dc=vcd,\quad db=vbd,\quad
 cb=bc,\quad da=ad+\dd bc .
\]
For a square matrix $B$ of size $r$ put
\[
 D(B)=\sum_{w\in S_r}(-v^{-1})^{\ell(w)}
 B_{1,w(1)}\cdots B_{r,w(r)},
\]
where $\ell$ counts inversions. Write $D_I=D(x_{I,I})$ with the
indices of $I$ listed increasingly. We distinguish two conventions
for the coefficients in \cite[(5.8)--(5.9)]{KS}.
\begin{equation}\label{eq:alpha}
 \alpha_k^{\rm min}=\sum_{|I|=k}D_I,\qquad
 \alpha_k^{\rm sub}=[t^k]D(I_n+tx).
\end{equation}
The first occurs in the example on p.~431 and the second makes
entrywise substitution in the full permutation formula, with $t$
central. The latter counts inversions involving fixed letters outside
the selected set as well. Both give $\alpha_0=1$, and we set
$\alpha_k=0$ outside $0\le k\le n$. For $\lambda\vdash n$ let
\[
 A=\bigl(\alpha_{\lambda'_i-i+j}\bigr)_{1\le i,j\le\lambda_1}.
\]
Use the ordinary determinant with products taken in row order.
This specifies the expression even without any commutativity
assumption on the directly substituted coefficients.

\subsection*{Trace span}
Let $H_r$ denote the type $A$ Hecke algebra with generators $t_i$
satisfying the braid relations, distant commutation and
$t_i^2=1+\dd t_i$. Write $t_w$ for the product along a reduced
expression, in the modified basis of \cite[(4.1)]{KS}.
For weakly increasing words $u,z$ of length $r$ selecting rows and
columns of a matrix $B$, define
\begin{equation}\label{eq:imm}
 \Imm_f(B;u,z)=\sum_{w\in S_r} f(w)
 B_{u_1,z_{w(1)}}\cdots B_{u_r,z_{w(r)}} .
\end{equation}
This is evaluation of the row-ordered formula of
\cite[p.~416 and (4.5)]{KS}. Repeated rows or columns need not
themselves form a quantum matrix. No permutation-dependent
weight is inserted when two selected labels coincide.

For a trace $\tau:H_r\to K$ put $f(w)=\tau(t_w)$. Multiplication
by a simple generator on either side gives, for $s=s_i$,
\begin{equation}\label{eq:trace}
 f(sw)+[\ell(sw)<\ell(w)]\dd f(w)
 =f(ws)+[\ell(ws)<\ell(w)]\dd f(w).
\end{equation}
Here brackets denote indicators. Conversely, these identities
extend $f$ linearly on the basis to a trace since the generators
can be moved around a product one at a time. We compose
permutations as functions. The opposite multiplication on
one-line labels in \cite[p.~414]{KS} interchanges the two sides of
\eqref{eq:trace} and leaves the column word of \eqref{eq:imm} intact.

Let $\Span(B)$ be the $K$-span of \eqref{eq:imm} over all sizes,
all such pairs of words and all $f$ satisfying \eqref{eq:trace}.
This includes every linear combination using irreducible characters.

\begin{theorem}\label{thm:main}
For either choice in \eqref{eq:alpha} the following statements hold.
\begin{enumerate}
\item If $v^2\ne1$, take $\lambda=(3,3,3,2,2,1,1)$ and specialize
$x$ to a diagonal matrix of fifteen independent indeterminates.
Then $\det A\notin\Span(A)$.
\item If $v\ne1$, take $\lambda=(2,1,1,1)$ and let $x$ be the
generic $5\times5$ quantum matrix. Then $\det A\notin\Span(x)$.
\end{enumerate}
\end{theorem}

\subsection*{Relation to a positive identity}
Jing, Liu and Zhang \cite[pp.~3--4, (3.3), Theorem~5.6]{JLZ}
prove a quantum Goulden--Jackson identity using tensor-space
matrix coefficients. The distinction matters on repeated labels.
For instance, for $u=z=11$ the sign character in \eqref{eq:imm}
gives $(1-v^{-1})x_{11}^2$. At generic parameter the antisymmetric
projector kills the tensor with both indices equal, since the
Hecke generator acts there by $v$. Our obstructions concern
precisely \eqref{eq:imm} and are compatible with their identity.

\section{Submatrices of the Jacobi--Trudi matrix}

The diagonal specialization respects all the quantum matrix
relations. The correction term $bc$ vanishes and the diagonal
entries commute. Both sets of coefficients become elementary
symmetric polynomials $e_k$ in the diagonal entries.
As $\lambda'=(7,5,3)$, we obtain
\[
 A=\begin{pmatrix}e_7&e_8&e_9\\e_4&e_5&e_6\\e_1&e_2&e_3\end{pmatrix}.
\]
These nine entries are algebraically independent. Indeed the
lexicographic leading monomial of $e_k$ is $x_{11}\cdots x_{kk}$,
and products of the $e_k$ with distinct exponent vectors have
distinct leading monomials.

Project onto the six monomials using each row and column once,
treating the nine entries as variables. Only $r=3$ and $u=z=123$
can contribute. The six coefficients of every element of
$\Span(A)$ therefore obey \eqref{eq:trace}. The determinant would
require $f(w)=(-1)^{\ell(w)}$. With $w=s_2s_1$ and $s=s_1$,
equation \eqref{eq:trace} gives
\[
 f(s_1s_2s_1)=f(s_2)+\dd f(s_2s_1),
\]
forcing $-1=-1+\dd$. This proves the first assertion. Any
universal scalar identity before specialization would have
survived this substitution.

\section{Submatrices of the original quantum matrix}

Now $\lambda'=(4,1)$, so $\det A=\alpha_4\alpha_1-\alpha_5$.
Every quantum matrix relation preserves both the row and the column
multiset. Keep only the component where each multiset is
$\bb=11234$. The only possible four-set is $[4]$, and the singleton
must be $1$. In direct substitution the unused fifth letter is
fixed at the end and introduces no inversions. Thus the component is
\begin{equation}\label{eq:target}
 D_{[4]}x_{11}=x_{11}D_{[4]} .
\end{equation}
The equality follows from centrality of the full determinant in the
leading $4\times4$ quantum matrix algebra
\cite[(3-5), (3-21)]{Br}, with Brundan's parameter $v^{-1}$.
The column-ordered and row-ordered determinants agree by commuting
inverted pairs of entries in opposite corners.

Use monomials with weakly increasing row indices and weakly
increasing column indices within each row. These form
a basis. Indeed, swapping a row descent by the defining relations
reduces row inversions in every resulting term, and ties can then
be sorted by scalar factors. This gives a spanning set of the same
size in each degree as the monomial basis in
\cite[(3-10)]{Br}, since both orders have one monomial per matrix
of entry multiplicities. The integral basis there specializes to
every $K$ and $v\ne0$.

For an element with these margins, record the coefficients
$a,b,c,d$ of four ordered monomials specified by their column words.
Removing the first letter in \eqref{eq:target} gives the permutation
in the leading determinant, hence
\begin{equation}\label{eq:values}
\begin{array}{c|rrrr}
 & a & b & c & d\\
 \text{column word}&11243&11342&12134&12143\\ \hline
 x_{11}D_{[4]}&-v^{-1}&v^{-2}&-v^{-1}&v^{-2}.
\end{array}
\end{equation}

\begin{lemma}\label{lem:relation}
The component of each element of $\Span(x)$ satisfies
\begin{equation}\label{eq:test}
 c+d=(1+v)(a+vb).
\end{equation}
\end{lemma}
\begin{proof}
The only contributing words are $u=z=\bb$. Fix a trace $\tau$
on $H_5$ and put $C=1+t_1$ and $P=1+vt_1$. For the first two
column words the two permutations of the labels of the repeated
column give
\[
 a=\tau(t_4 C),\qquad b=\tau(t_3t_4 C).
\]
For the last two words the shortest representatives are $s_2$
and $s_2s_4$. For either representative $w$ there are four
possibilities $w,s_1w,ws_1,s_1ws_1$, with lengths
$\ell(w),\ell(w)+1,\ell(w)+1,\ell(w)+2$. Left multiplication
interchanges the two equal labels, and right multiplication
reverses the first two positions. The latter contributes the
factor $v$ when those columns are sorted in the first row. Thus
\[
 c=\tau(Ct_2 P)=(1+v)\tau(t_2P),\qquad
 d=\tau(Ct_2t_4 P)=(1+v)\tau(t_2t_4P).
\]
The simplifications use cyclicity and $PC=(1+v)P$.

It remains to compare four pairs of traces.
\begin{align*}
 \tau(t_4)&=\tau(t_2),&
 \tau(t_1t_4)&=\tau(t_2t_4),\\
 \tau(t_3t_4)&=\tau(t_1t_2),&
 \tau(t_1t_3t_4)&=\tau(t_1t_2t_4).
\end{align*}
Each generator is invertible with inverse $t_i-\dd$.
By the braid relations, conjugation by $t_1t_2t_3t_4$ sends $t_i$
to $t_{i+1}$ for $i\le3$. Its square gives the first and third
equalities. Conjugation by $t_1t_2$ sends $t_1$ to $t_2$ while
fixing $t_4$. Finally let $w_0$ be the longest permutation in
$S_5$. The generator rules give $t_i t_{w_0}=t_{w_0}t_{5-i}$,
because $s_iw_0=w_0s_{5-i}$ and both products shorten length.
This conjugation sends $t_1t_2t_4$ to $t_4t_3t_1$. Cyclicity
and distant commutation give the last equality. Expanding $C$ and
$P$ now yields \eqref{eq:test}.
\end{proof}

For the determinant, \eqref{eq:values} gives $a+vb=0$ but
$c+d=(1-v)/v^2\ne0$. This proves the second assertion of
Theorem~\ref{thm:main}. The argument uses no coefficients on the
other four-sets and makes no assumption about minimal degree.

\section*{Verification and disclosure}

The accompanying Lean~4 project verifies both finite obstructions
for the stated fields and parameters. For the five-letter test it
constructs a linear functional on words that kills every defining
relation in every left and right context. This checks the
separation without invoking the basis and centrality results
used in the written proof. It also verifies the trace condition
for matrix families satisfying the two generator multiplication
rules. The interpretation of the cited problem and comparison
with other immanant definitions are part of the written argument.
The source archive includes a separate Laurent polynomial check
of \eqref{eq:values} and \eqref{eq:test}.

OpenAI Codex contributed extensively to the mathematics, formal
proofs, computations and writing. This unrefereed preprint is
primarily AI-generated and has not undergone human review.

\end{document}